\documentclass[10pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[a5paper,inner=16mm,outer=16mm,top=17mm,bottom=18mm,
            headheight=12pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,
            urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\kk}{\Bbbk}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\ii}{\imath}
\newcommand{\U}{\mathcal U^\ii}
\newcommand{\s}{\varsigma}

\newcommand{\M}{\mathcal M}
\newcommand{\G}{\mathcal G}
\newcommand{\V}{\mathcal V}
\newcommand{\B}{\mathcal B}
\newcommand{\vac}{\mathbf 1}

\newcommand{\ev}{\operatorname{ev}}
\newcommand{\coev}{\operatorname{coev}}
\newcommand{\nf}{\operatorname{nf}}
\newcommand{\grdim}{\operatorname{grdim}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\DeclareMathOperator{\im}{im}
\title[Graded cyclotomic Brauer algebras]{A finite graded presentation of cyclotomic Brauer algebras by boundary dots and matchings}
\date{27 December 2026 \quad AI-generated research draft}
\begin{document}
\begin{abstract}
We give a finite homogeneous presentation and a basis algorithm for
the admissible cyclotomic Nazarov--Wenzl algebra. The generators
are word idempotents, dots, crossings and adjacent cup--cap
diagrams. We present each space between two words over the
polynomial ring of its boundary dots. All cyclotomic relations
in this presentation come from closing two extra output points
of undotted matchings. This gives finite matrices for the Hilbert
series and a basis of homogeneous diagrams in every rank.
The basis lifts over the polynomial ring of coefficients of
the local cyclotomic factors. We also explain a distinction
between two dot exponents in the half-integral presentation.
\end{abstract}
\maketitle

\section{Introduction}
Gao, Rui and Song ask for an intrinsic description by generators
and relations of the grading on the cyclotomic Brauer algebra
\cite[p.~73, after Corollary 8.7]{GRS}. The question arises
because a description as the endomorphisms of a sum of words
of length $n$ in a quotient of a $2$-category still allows
relations passing through arbitrarily long words. Even a basis
of the affine morphism spaces gives only a spanning set after
taking the cyclotomic quotient.

We use the convention of Brundan, Savage and Webster
\cite[Definitions 3.5 and 10.5]{BSW}. Their comparison theorem
gives the grading for arbitrary spectra. The half-integral
specialization uses the signed multiplicities of the roots on
both orientations. In Section~\ref{sec:sign} we check this detail
against the notation of \cite{GRS}. For the integral construction
see also Gao, Rui, Song and Wu \cite{GRSW}.
The algebra considered here is the degenerate cyclotomic
Nazarov--Wenzl algebra. All parameters are admissible in the
full rank sense of Rui and Song \cite{RS}.

Take an algebraically closed field $\kk$ of characteristic
different from two and a monic polynomial
\[
 f(z)=\prod_{i\in\kk}(z-i)^{m_i},\qquad
 a=\sum_i m_i>0 .
\]
For $n\ge0$ let $W_n(f)$ denote the endomorphism algebra on $n$
strands in the cyclotomic Brauer category with polynomial $f$.
Write $D_n=a^n(2n-1)!!$, with $(-1)!!=1$.
Here and below, an algorithm over $\kk$ uses exact field operations
and equality of the input colors. We take the factored form of
$f$ as input.

\begin{theorem}\label{main}
For all $n$ the graded algebra $W_n(f)$ has the finite presentation
of Section~\ref{sec:alg}. Its generators fall into four families.
\begin{enumerate}
\item mutually orthogonal word idempotents $e_X$,
\item a dot at each place of a word,
\item a crossing at each adjacent pair,
\item a turn from $(-i,i)$ to $(-j,j)$ at any adjacent pair.
\end{enumerate}
The relations are homogeneous. Their coefficients are obtained
by affine diagram straightening and finite linear algebra.
The procedure in Section~\ref{sec:basis} selects a homogeneous
basis of $D_n$ dotted reduced matchings. The same diagrams
give a free basis in the universal graded deformation with the
local multiplicities fixed.
\end{theorem}

The presentation uses local generators. Its relations can
depend on the full word. In particular this gives a matrix
algorithm for a presentation of Khovanov--Lauda--Rouquier
type, without asserting a bounded number of positions in
every relation. It requires neither a multiplication table
of $W_n(f)$ nor a choice of primitive idempotents.

The main point is a presentation of the vector spaces that
precedes the algebra presentation. For words $X,Y$, let $S$
be the polynomial ring of the dots on their two boundaries.
Choose one generator for each undotted reduced matching.
One group of relations moves dots to preferred endpoints.
The second group comes from matchings with two extra outputs.
Writing $i^*=-i$, its columns have the form
\begin{equation}\label{outline}
  X \xrightarrow{\ D\ } Y i^* i
    \xrightarrow{\ 1_Y\ev_i(1_{i^*} f_i(x))\ } Y ,
\end{equation}
where $f_i(x)=x^{m_i}$ in the original problem. Only matchings
in which the two new points lie on different strings are
needed. In particular, no unbounded family of powers has to
be imposed at these two points. This assertion is proved in
Section~\ref{sec:cap} using adjunction on the affine side.
It works also for rectangles with unequal boundary lengths.

\section{Preliminaries}\label{sec:pre}
\subsection{Conventions}
Put $I=\kk$, $h=1/2$, $\epsilon=a\bmod 2$ in $\{0,1\}$,
and use the Cartan and parameter data
\[
 a_{ij}=2\delta_{ij}-\delta_{i,j+1}-\delta_{i,j-1},
 \quad \tau i=-i,\quad \s_i=\delta_{i,h}-\delta_{i,0}.
\]
In $X_{\rm wt}=\bigoplus_{i\in I}\Z\varpi_i$ put
$\alpha_i=\sum_j a_{ji}\varpi_j$, $\tau\varpi_i=\varpi_{-i}$.
Let $\pi$ be the quotient by $(1+\tau)X_{\rm wt}$. For
$\nu=\pi(\widehat\nu)$ write $\nu_i=\widehat\nu_i-\widehat\nu_{-i}$
in fundamental weight coordinates. The source is
\begin{equation}\label{source}
 \lambda=\pi\left(\sum_i m_i\varpi_i+\epsilon\varpi_h\right).
\end{equation}
We use the graded diagram calculus $\U$ of
\cite[Definition 3.5, (3.19)--(3.31)]{BSW}, with parameters
(3.7)--(3.18) there, using (3.11) and a fixed choice of the signs
in (3.6). This reference fixes the scalars in all affine
straightenings in the formulas below. One may choose a sign on
each nonzero pair $\{i,-i\}$ with $h$ positive, and a square root
of $-1$ in the field. In the notation of that reference the
crossing polynomials are
\[
 Q^\ii_{ij}(x,y)=(-1)^{\delta_{i,-j}}t_{ij}(x-y)^{-a_{ij}}
 \quad(i\ne j),\qquad Q^\ii_{ii}=0.
\]

A word is written from left to right, with the rightmost
letter acting first. A letter $i$ takes the weight $\nu$
on its right to $\nu-\pi(\alpha_i)$ on its left. Vertical
composition is read from the bottom upwards, and $ba$ means
first $a$ then $b$. Write $1_X$ for an identity strand diagram
and $\vac$ for the empty word at $\lambda$. Words always
include their right-hand weight when it is not determined
by context. In the column at $\lambda$, we take morphisms
between words with different target weights to be zero.

A dot $x$ has degree two. A crossing $ij\to ji$ has degree
$-a_{ij}$. For $i^*=-i$ the cap and cup
\[
 \ev_i:i^*i\longrightarrow \varnothing,\qquad
 \coev_i:\varnothing\longrightarrow i^*i
\]
both have degree $d_i(\nu)=1+\s_i-\nu_i$ when the region on
their right is $\nu$. The zigzag identities involve opposite
cups and caps. Their degrees cancel since
\begin{equation}\label{snake}
 d_i(\nu)+d_{-i}(\nu-\pi(\alpha_i))
   =2+\s_i+\s_{-i}+a_{-i,i}-2=0 .
\end{equation}
The same formula includes the fixed color $0$. A dot changes
sign across a bend. Distinct dots on parallel strands commute.

\subsection{The coefficient ring and bubbles}
Work over the graded ring
\begin{equation}\label{ring}
 A=\kk[c_{i,r}\mid 1\le r\le m_i],\quad
 \deg c_{i,r}=2r,\quad
 f_i(u)=u^{m_i}+\sum_{r=1}^{m_i}c_{i,r}u^{m_i-r}.
\end{equation}
An empty sum gives $f_i=1$ if $m_i=0$.
Let $\mathfrak m=A_{>0}$ and set
$\widetilde f_i(u)=(-1)^{m_i}f_i(-u)$.
Use normalized bubble series $O_{\lambda;i}(u)$ with leading
term $u^{\s_i-\lambda_i}$ as in \cite[(3.42)]{BSW}.
At the right boundary impose
\begin{equation}\label{bubble}
 O_{\lambda;i}(u)
 =u^{\delta_{i,(-1)^\epsilon h}-\delta_{i,0}}\,
       \frac{\widetilde f_{-i}(u)}{f_i(u)}\,1_{\vac}.
\end{equation}
The expansions are at infinity. After the leading power is
removed, the coefficient of $u^{-r}$ is homogeneous of degree
$2r$. These coefficients define a character of the bubble
ring $R$ in \cite[(3.44)--(3.46)]{BSW}. Indeed the leading
power is $\s_i-\lambda_i$ by \eqref{source}, and the normalized
factors for $-i$ at $u$ and $i$ at $-u$ multiply to one.

Let $\V(X,Y)$ be the affine morphism space from $X$ to $Y$
tensored over the rightmost bubble ring with $A$ by this
character. Since a rightmost bubble commutes past vertical
composition by interchange, these spaces form an $A$-linear
category. Moreover the relations \eqref{bubble} generate
exactly this base change. Whiskering a relation at the empty
word on the left and composing above and below gives the
right multiplication by the corresponding bubble difference,
and every such product is obtained in this way.

Denote by $\M(X,Y)$ the quotient by the additional relations
\begin{equation}\label{poly}
                  f_i(x)=0\quad\text{on }i\vac
\end{equation}
under all left whiskerings and compositions. Here left
whiskering is juxtaposition of an identity diagram on the left.
The interchange law also permits arbitrary diagrams on that
side. The spaces on words are unchanged by taking the additive
idempotent completion. Subscripts $0$ and $l$ on these spaces
will denote base change to $\kk=A/\mathfrak m$ and to
$A_l=A/\mathfrak m^l$, respectively, where $l\ge1$.
All these base changes give exactly the presentations with
the specialized coefficients, by right exactness of tensor
product.

\subsection{Two input theorems}\label{sec:inputs}
We record the precise results used below.
\begin{enumerate}
\item By the non-degeneracy theorem of Brundan, Wang and Webster
\cite[Definition 5.8 and Theorem 5.10]{BWW}, in the form
\cite[Theorem 3.6]{BSW}, affine morphisms are free over $R$
on reduced colored matchings with arbitrary dots at one
chosen position per string. Thus the same list is a free
$A$-basis of $\V(X,Y)$. Each reduced shape is taken without
loops, zigzags or bigons, one representative per matching.
A through string preserves color and a horizontal pair has
opposite colors.
\item The comparison of Brundan, Savage and Webster
\cite[Theorem 10.8 and its proof]{BSW} applies over $A_l$ to
\[
                       F(z)=\prod_i f_i(z-i).
\]
Indeed $A_l$ is finite dimensional local and the nonleading
coefficients of the local factors lie in its maximal ideal.
The Brauer strand power of length $n$ is sent to the sum
of the words of length $n$ at \eqref{source}. The original
dot on a color $i$ is $i+x$. The normally ordered basis of
Rui and Song \cite[Theorem C]{RS}, with the base change
in \cite[Remark 10.3]{BSW}, makes the endomorphism space
of this sum free of rank $D_n$ over $A_l$. The empty word
has endomorphism ring $A_l$ by the scalar map. At $l=1$ the
comparison defines the grading on $W_n(f)$ used here.
\end{enumerate}
In terms of the original Brauer dot the moment convention is
\[
 z-\tfrac12+\sum_{r\ge0}\omega_r z^{-r}
  =\bigl(z-(-1)^a/2\bigr)\prod_i
                    \left(\frac{z+i}{z-i}\right)^{m_i}.
\]
This is the left action convention of \cite[Definition 10.1]{BSW}
after multiplying the normalized bubble series by $z$.

\section{A presentation over the boundary dot ring}\label{sec:cap}
\subsection{Affine normal coordinates}
Fix $X,Y$ and write $E$ for the set of endpoints, keeping
top and bottom disjoint. Let
\[
 S=A[z_p\mid p\in E],\qquad \deg z_p=2 .
\]
A variable at the top acts by postcomposition with a dot
and one at the bottom by precomposition. These operations
commute. The action is on a space of morphisms. We are not
claiming that dots are central in an endomorphism algebra.

Use the following choice of reduced diagrams. For the input
pairs successively take one of shortest span among those
remaining, move its left endpoint through the intervening
points to its partner by adjacent crossings, then cap.
Repeat the reflected procedure at the top. Join the surviving
through strings by a reduced permutation diagram. This has
no bigon. In fact no other remaining pair has both points
strictly inside the chosen span, so the moving strand meets
each intervening strand only once. Two through strings meet
only in the permutation portion. These diagrams have all
caps below all cups. Take a preferred endpoint on each
string, and put its dots immediately next to that endpoint.

Write $\mathcal D(X,Y)$ for the finite set of these undotted
diagrams and
\[
                      P(X,Y)=\bigoplus_{D\in\mathcal D(X,Y)} S[D],
             \qquad \deg[D]=\deg D .
\]
If no matching exists the sum is zero. For a diagram $b$ let
$\nf(b)\in P(X,Y)$ be its expansion in the affine basis
after \eqref{bubble}, writing the dots as powers of the
preferred variables. This is a vector space normal form
with coefficients in $A$.

Here are details about computing this operation. Apply the
straightening of \cite[Lemma 5.9]{BWW} using the relations
\cite[(3.22)--(3.31)]{BSW} and then evaluate the rightmost
bubble coefficients by \eqref{bubble}. Only coefficients of
specified powers in Laurent expansions enter the local
relations. The crossing filtration in \cite[(8.19) and the
paragraph following it]{BSW} implies that a diagram with at
most $b$ crossings uses only reduced shapes with at most
$b$ crossings. Moving a mark across a crossing has the
ordinary transported dot as leading term, with corrections
having fewer crossings. A bend changes its sign. Consequently
changing the marks gives a triangular change of basis with
diagonal entries $\pm1$. This also proves that the endpoint
choices above are legitimate, as noted explicitly in
\cite[p.~59, after (9.11)]{BSW}.

One can compute the same operation by linear algebra if a
choice of straightening moves is inconvenient. For fixed
boundaries and degree the list of candidate marked monomials,
including coefficient monomials in $A$, is finite. Enumerate
linear consequences of the affine relations and the rightmost
bubble values in this degree, by increasing size of the
expressions, and test when the given diagram is in the span
of the candidates modulo these consequences. It suffices to
use colors in the sign closure of the boundary and diagram
colors. Indeed the relations for these strands restrict to
that full subdatum, with ambient weight coordinates retained,
and the reduced diagrams on them span by the same crossing
induction. That induction uses only dot slides,
the two- and three-crossing relations, curls,
bubble slides and zigzags, which introduce at most the opposite
colors. This gives a finite derivation of an
expansion, so the search terminates. Independence makes
the answer unique. No cyclotomic morphism space or unknown
dimension is used in $\nf$.

For the two endpoints $p,q$ of a string of $D$, with $p$
preferred, put $\eta=1$ for a through string and $\eta=-1$
for a horizontal string. Include the column
\begin{equation}\label{move}
    (z_q-\eta z_p)[D]-\nf((z_q-\eta z_p)D).
\end{equation}
On the right of $\nf$ the two variables stand for actual
boundary dots. Thus this column is computed by moving just
one dot. The normal form there involves strictly fewer
crossings than $D$.

\begin{lemma}\label{presaff}
The quotient of $P(X,Y)$ by the $S$-span of \eqref{move}
is $\V(X,Y)$ by $[D]\mapsto D$.
\end{lemma}
\begin{proof}
Every column maps to zero. On a term with an unpreferred
variable use \eqref{move} to replace one copy by its signed
preferred variable plus the correction. Terms in the correction
have fewer crossings, regardless of their dot powers. The
leading term has one fewer unpreferred factor. Induction on
these two nonnegative integers in lexicographic order proves
spanning by preferred monomials. Their images are independent
by the affine basis theorem after base change.
\end{proof}

\subsection{Bending the cyclotomic ideal}
For each color $i$ let
\[
 b_i=\ev_i(1_{i^*}\otimes f_i(x)),\qquad
 \partial_i(T)=(1_Y\otimes b_i)T
 \quad(T\in\V(X,Yi^*i)).
\]
The dot in this formula sits on the rightmost leg.
Only the old boundary variables act on the domain of
$\partial_i$. With that action the map is $S$-linear of degree
$d_i(\lambda)+2m_i$.

\begin{lemma}\label{bend}
The sequence of $S$-modules
\begin{equation}\label{right}
 \bigoplus_{i\in I}\V(X,Yi^*i)
 \xrightarrow{\ \sum\partial_i\ }\V(X,Y)
 \longrightarrow \M(X,Y)\longrightarrow0
\end{equation}
is exact. For a graded sequence shift the summand for $i$
up by $d_i(\lambda)+2m_i$.
\end{lemma}
\begin{proof}
The images belong to the ideal. In the other direction the
ideal on words is spanned by composites
\begin{equation}\label{ideal}
 X\xrightarrow{a}w i
   \xrightarrow{1_w\otimes f_i(x)} w i\xrightarrow{b}Y .
\end{equation}
Indeed their span is closed under both compositions and
left whiskering and contains the generators. Finite sums
and summands of words give the same span by inserting
inclusions and projections.

Lift $a,b$ to affine diagrams over $A$ before evaluating
rightmost bubbles. By the zigzag identity the mate
\[
 b^\sharp=(b\otimes 1_{i^*})(1_w\otimes\coev_{i^*})
             :w\longrightarrow Y i^*
\]
satisfies $b=(1_Y\otimes\ev_i)(b^\sharp\otimes 1_i)$.
The source weight of $w$ is $\lambda-\pi(\alpha_i)$.
Thus we use the mate in the affine calculus and return
to the source $\lambda$ before evaluating any bubbles.
By interchange, \eqref{ideal} is
\[
              \partial_i\big((b^\sharp\otimes1_i)a\big).
\]
The equality descends to $\V$. It only needs a choice of
lifts, since the claim concerns the image of $\partial_i$.
\end{proof}

\begin{lemma}\label{isolated}
For each $s\ge0$ the scalar in $A$ obtained by closing a
rightmost cup against $b_i$ with $s$ additional dots on its
right leg is zero.
\end{lemma}
\begin{proof}
The composite is a rightmost bubble expression and evaluates
to some $c\in A$. It is zero after imposing \eqref{poly}.
After base change to $A_l$ the scalar map on the empty word
is injective by Section~\ref{sec:inputs}. Hence
$c\in\mathfrak m^l$ for every $l$. A polynomial lying in
all these powers is zero. Dots on the other leg give the
same assertion up to a sign.
\end{proof}

For each $i$ among the colors of $X,Y$ and their negatives
form the following finite list. Take one reduced diagram $T$
for each matching from $X$ to $Y i^* i$ in which the last
two output points are on distinct strings. Include the column
\begin{equation}\label{close}
                         \nf\big((1_Y\otimes b_i)T\big).
\end{equation}
Here $T$ is \emph{undotted}. All powers contributed by
$f_i$ are included, even for a repeated root. If $m_i=0$
the cap is undecorated.

\begin{theorem}\label{module}
Let $C(X,Y)$ be the matrix with rows indexed by $D$ and
columns \eqref{move} and \eqref{close} over $S$. With the row
and column degrees specified by the diagrams it is homogeneous
and
\begin{equation}\label{cok}
             \M(X,Y)\ \cong\ P(X,Y)/\im C(X,Y).
\end{equation}
The construction commutes with every change of the coefficient
ring $A$.
\end{theorem}
\begin{proof}
In \eqref{right}, choose affine representatives differently
for the two types of input to $\partial_i$. If the new points
are matched together, take that cup to be isolated at the
far right of a reduced diagram on the old boundary. Use a
mark on the cup and one on each old string. Closing such a
basis vector yields the old diagram times the scalar of
Lemma~\ref{isolated}, hence zero.

Otherwise every string meets an old endpoint. Choose its mark
there. All dotted versions are old boundary multiples of the
undotted matching. Moreover the color on either new point must
occur up to sign on the old boundary. Thus only the listed
$i$ are needed and, by $S$-linearity, their entire contribution
is generated by \eqref{close}. Lemmas~\ref{presaff} and
\ref{bend} prove \eqref{cok}. All the maps used are homogeneous
after shifting by their degrees. Base change follows from
the presentation as a cokernel and the corresponding property
of the diagram quotient.
\end{proof}

\begin{remark}
In constructing the matrix the only affine boundary types
for normal coordinates are $(X,Y)$ and $(X,Y i^* i)$.
Equation~\eqref{right} explains why longer intermediate words
give no further columns. The assertion concerns boundary
lengths and does not require a bound on the intermediate
steps of every possible affine straightening.
\end{remark}

\section{Homogeneous bases and deformation}\label{sec:basis}
\subsection{Finitely many words}
Let $J_1=\{i,-i\mid m_i>0\}$ and
$J_{s+1}=J_s\cup(J_s+1)\cup(J_s-1)$. For $n>0$ take
$\mathcal W_n=J_n^n$ and $\mathcal W_0=\{\varnothing\}$.
Write
\[
 H_n=\bigoplus_{X,Y\in\mathcal W_n}\M(X,Y)
\]
with composition as matrix multiplication. All algebras
and bases in this section refer to total graded morphisms.

\begin{lemma}\label{finite}
Every word of length $n$ outside $\mathcal W_n$ is zero in the
quotient. The module $H_n$ is bounded below in degree, and its
homogeneous pieces are finite dimensional over $\kk$.
\end{lemma}
\begin{proof}
A nonzero word has a nonzero suffix at each length, since the
ideal is stable under left whiskering. For length one the
assertion follows from \eqref{poly}. Suppose the letters of a
nonzero suffix of length $s$ belong to $J_s$. If the next letter
lies outside $J_{s+1}$ it is neither equal, opposite nor adjacent
to any of these letters. Each crossing past them is invertible
by \cite[(3.30)]{BSW}. Moving this letter to the right gives
a word killed by \eqref{poly}, a contradiction. For the last
assertion use the affine basis with finitely many shapes in
each of finitely many corners. Dots and coefficient variables
all have strictly positive degree.
\end{proof}

\subsection{The matrices over the field}
For each pair in $\mathcal W_n$ specialize the columns
\eqref{move}, \eqref{close} at $c_{i,r}=0$. In degree $d\in\Z$
take as rows all $z^\alpha[D]$ of that degree in the free
module. For each column take all its monomial multiples of
degree $d$, written as vectors in those rows. Write $C_d$
for the resulting numerical matrix and $p_d$ for its number
of rows. Rows and columns of incompatible degree are absent.
For example a row generator $D$ contributes monomials of
ordinary total degree $(d-\deg D)/2$, provided this is a
nonnegative integer. We suppress $X,Y$ in these symbols.

\begin{corollary}\label{dim}
With $q$ recording the grading,
\[
 \grdim \M_0(X,Y)=
      \sum_{d\in\Z}\bigl(p_d-\operatorname{rank}_\kk C_d\bigr)q^d.
\]
A homogeneous basis is obtained by extending the column span
in each degree by successive unit vectors from the rows with
preferred variables only. Retain a vector exactly when it
increases the rank.
\end{corollary}
\begin{proof}
The degree $d$ part of the relation module is the span of
precisely the stated multiples. Theorem~\ref{module} gives
the formula. Lemma~\ref{presaff} gives spanning by preferred
monomials, so the retained vectors project to a basis.
\end{proof}

Fix any ordering of the rows within each degree. For identities
one may give priority to undotted identity diagrams. Each
retained vector represents an actual dotted diagram. Write
$\B(X,Y)$ for their union over degrees and $\B_n$ for the
union over corners. These are finite lists. For explicit
stopping bounds let
\[
  b_-=\min_D\deg D,\qquad b_+=\max_D\deg D
\]
over all undotted shapes occurring at length $n$. It suffices
to process the integer degrees
\begin{equation}\label{range}
             b_-\ \le d\le\ b_++2n(D_n-1).
\end{equation}
Indeed $\dim_\kk H_n/\mathfrak mH_n=D_n$ by
Section~\ref{sec:inputs} and Lemma~\ref{finite}. A dot in a
word corner has $D_n$-th power zero because its nonzero
successive powers starting with the word identity have
different degrees. Each preferred mark is at the boundary
and the number of strings is $n$. Thus any preferred monomial
with an exponent $\ge D_n$ dies. This argument bounds
\emph{survivors}. One must still use the complete row and
column sets in each processed degree. In practice one can
also stop as soon as the total number retained is $D_n$.

\begin{theorem}\label{free}
The diagrams $\B_n$ lift without alteration to a free
homogeneous $A$-basis of $H_n$. Consequently every corner
is free on its own list $\B(X,Y)$. The same bases work after
arbitrary scalar extension of \eqref{ring}.
\end{theorem}
\begin{proof}
Use the diagrams as images of the generators of a free graded
$A$-module $L$ of rank $D_n$, with the indicated shifts.
The map $L\to H_n$ is surjective modulo $\mathfrak m$. Its
cokernel is bounded below by Lemma~\ref{finite}. If nonzero,
an element in the least nonzero degree could not be a sum
of multiples of elements of lower degrees by positive-degree
coefficients. This contradicts vanishing modulo $\mathfrak m$.
The map is therefore onto.

Modulo $\mathfrak m^l$ both modules are free of rank $D_n$
by Section~\ref{sec:inputs}. The resulting surjection is an
isomorphism, for instance by the determinant criterion over
a local ring. Any element of the kernel belongs to
$\bigcap_l\mathfrak m^l L=0$. Projecting to a corner proves
the second assertion. The last follows by tensoring this
basis isomorphism and using Theorem~\ref{module}.
\end{proof}

This argument proves freeness for the graded diagram
deformation. The comparison with a Brauer algebra over the
coefficient ring has been invoked only at the Artinian
local quotients in Section~\ref{sec:inputs}. At a distant
specialization the original local factors can cease to be
coprime with one another after translation.

\section{An algebra presentation on words of one length}\label{sec:alg}
We give the relations as finite families of polynomials in
arrows. All coefficients are determined before forming the
algebra.

\subsection{Arrows and diagrams}
Use the path algebra over $A$ on vertices $\mathcal W_n$,
writing a path product in composition order. The stationary
paths $e_X$ are pairwise orthogonal with sum $1$.
The arrows, collectively denoted by $\G$, are as follows.
The expressions $L,R$ in the table stand for the left and
right subwords. Put $\nu=\lambda-\pi(\sum_{r\in R}\alpha_r)$,
counting all occurrences in $R$.
\[
\begin{array}{c|c|c}
 \text{arrow}&\text{source and target}&\text{degree}\\ \hline
 y& LiR\to LiR & 2\\
 \psi& LijR\to LjiR &-a_{ij}\\
 t_{j\leftarrow i}& Li^*iR\to Lj^*jR &d_i(\nu)+d_j(\nu)
\end{array}
\]
Use one arrow at each indicated place and for each compatible
choice of colors in $J_n$. Its diagram is the dot, the
crossing, or $\coev_j\ev_i$, respectively, with the remaining
strands straight. The letter $t$ with an arrow in its subscript
is unrelated to the scalars $t_{ij}$. At $n=0$ the list of
arrows is empty.

\begin{lemma}\label{paths}
Each preferred dotted matching $D$ of equal boundary lengths
has a path $w_D$ of these arrows with the same value in the
affine calculus and the same degree. In particular the images
of $\G$ and the vertex idempotents generate $H_n$.
\end{lemma}
\begin{proof}
Use the chosen representatives in Section~\ref{sec:cap}.
Boundary dots and strings of crossings already give paths.
If there is a cap, peel off the first cap from the bottom
and the last cup from the top, after removing the exterior
crossings and dots. It suffices to treat
\[
                         U_s^b\, g\, A_t^c ,
\]
where $g$ is a diagram on $n-2$ inputs and outputs, $A_t^c$
deletes $c^*c$ at positions $t,t+1$, and $U_s^b$ inserts
$b^*b$ at $s,s+1$. Positions here count from the left.
The middle diagram still has caps below cups.

Move the cap one place left whenever $t>1$. If the letter
just to its left is $a$, the zigzag gives
\[
           A_t^c=A_{t-1}^{-a}\bigl(U_t^a A_t^c\bigr).
\]
Indeed after applying the parentheses the three letters
are $a,-a,a$ and the new cap deletes the first two.
The parentheses are one of our turns. Dually, when $s>1$
and the preceding letter is $a$, use
\[
           U_s^b=\bigl(U_s^b A_s^a\bigr) U_{s-1}^{-a}.
\]
Both moves preserve degree by \eqref{snake}. Repeat until
both positions are one. Interchange now gives
\[
         U_1^b g A_1^c=(1_{b^*b}\otimes g)(U_1^b A_1^c).
\]
For the first factor apply induction to $g$ and extend each
of its arrows on the left by $b^*b$. The algorithm uses
only old colors and their negatives, hence stays in the
alphabet $J_n$. The induction for shorter diagrams uses
this same alphabet. No division by a loop value is made.
This proves the assertion, including cases in which some
of the resulting vertices become zero in the quotient.
Generation follows from Theorem~\ref{free}.
\end{proof}

\subsection{The relations}
To interpret a monomial $z^\alpha[D]$ as a path, place
the bottom dot powers first, then $w_D$, then the top dot
powers. Take a fixed order of positions
on each side. Write $\ell$ for this $A$-linear operation
on $P(X,Y)$. We may and do choose $w_D$ for a preferred
dotted matching by applying $\ell$ to its preferred
monomial. For an undotted identity use the stationary path.

Impose the following relations, each in its indicated corner.
\begin{enumerate}
\item[\rm (R1)] Dots on a word commute.
\item[\rm (R2)] Impose $\ell(C)=0$ for every column $C$
of \eqref{move} and \eqref{close} for that corner.
\item[\rm (R3)] For each crossing or turn $g:Y\to Z$ and
each $D\in\B(X,Y)$ impose
\begin{equation}\label{prod}
                    g w_D=\ell\big(\nf(gD)\big).
\end{equation}
On the right, $gD$ is the stack in the affine calculus.
Only the rightmost bubble substitution is made in $\nf$.
\end{enumerate}
These are polynomial relations on the displayed finite quiver.
In particular \eqref{prod} uses the ordinary affine straightening
from Section~\ref{sec:cap}, with no reduction in the algebra
being presented. The list $\B(X,Y)$ is computed over the field
by Corollary~\ref{dim} and \eqref{range}. No undeclared extra
relations arise from empty corners.

\begin{theorem}\label{alg}
The path algebra modulo \textup{(R1)--(R3)} is isomorphic to
$H_n$ by evaluation of the arrows. The paths $w_D$ for
$D\in\B_n$ form a homogeneous free $A$-basis.
\end{theorem}
\begin{proof}
Denote the presented algebra by $P_n$. All the stated
relations hold on evaluation in $H_n$, giving a homomorphism
$\theta:P_n\to H_n$. For each corner give $e_Y P_n e_X$
the action of $S$ by left and right dot multiplication.
This is well defined by (R1) and associativity. The map
$\ell$ into this corner is then $S$-linear. Thus (R2)
annihilates the full column module including arbitrary
polynomial multiples. Theorem~\ref{module} gives an $A$-linear
map
\[
                 \sigma:H_n\longrightarrow P_n ,
                     \qquad \theta\sigma=1_{H_n},
\]
by summing the induced maps. In particular the images of
the basis diagrams are linearly independent.

The image of $\sigma$ contains all vertex idempotents.
It is stable under left multiplication by dots by the
$S$-linearity on each corner. It is spanned over $A$ by
the $w_D$ by Theorem~\ref{free}. Relation (R3) puts the
left product of each of these paths by any composable
crossing or turn back into that image. Other products
are zero. Starting at stationary paths, induction on path
length proves surjectivity of $\sigma$. This proves both
claims.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Theorem~\ref{alg} at $c_{i,r}=0$ and use the second
input in Section~\ref{sec:inputs}. Theorem~\ref{free}
gives the asserted deformation statement. The degree formulas
for the arrows and the shifts in Theorem~\ref{module} show
that all the relations respect the grading.
\end{proof}

\subsection{Relations independent of basis selection}
There is a second version useful when the presentation is
wanted before any matrix ranks have been calculated. In this
version (R1) and (R2) remain unchanged. Replace (R3) by the
following three families.
\begin{enumerate}
\item[\rm (A)] Impose \eqref{prod} for every \emph{undotted}
$D\in\mathcal D(X,Y)$ and every composable crossing or turn.
\item[\rm (B)] Dots off the active pair commute through
crossings and turns. For $\psi: LijR\to LjiR$ on positions
$p,p+1$ impose
\begin{align*}
 \psi y_p-y_{p+1}\psi
    &=\delta_{ij}e_{LijR}-\delta_{i,-j}t_{i\leftarrow j},\\
 y_p\psi-\psi y_{p+1}
    &=\delta_{ij}e_{LijR}-\delta_{i,-j}t_{i\leftarrow j}.
\end{align*}
Here the turn has the same exterior and places as $\psi$.
Omit a term if its Kronecker delta vanishes.
\item[\rm (C)] For a turn $g$ at $p,p+1$ and an undotted $D$
in which these two output points are paired to each other, impose
\[
         g y_{p+1}^{\,r} w_D
                =\ell\big(\nf(g y_{p+1}^{\,r} D)\big)
              \qquad(1\le r<D_n).
\]
\end{enumerate}

\begin{proposition}\label{alternate}
These replacements present the same algebra. In particular
the only stacks in \textup{(A)} and \textup{(C)} requiring
a positive dot power at the interface between the two diagrams
have a single specified position for that power.
\end{proposition}
\begin{proof}
Evaluation is well defined by affine straightening and
\cite[(3.28)]{BSW}. As before (R1) and (R2) give the
$S$-linear sections on corners. Denote the sum of their
images by $V$. It contains the stationary paths and is
stable under left and right dot multiplication.

Fix a turn $g$. On each shape $D$ choose a mark outside
the two affected output points on every string that has
such an endpoint. Only a string joining the two points
has no such choice. Mark it at $p+1$. With these choices
the dotted shapes with exponents $<D_n$ still span the
appropriate corner over $A$. Indeed arbitrary marks work
in the affine basis. In the special fiber larger powers
at any boundary point vanish by the argument for
\eqref{range}. Lifting the spanning assertion uses the
bounded-below degree induction of Theorem~\ref{free}.
The section sends each newly marked diagram to its actual
boundary dot product on $w_D$ by $S$-linearity, regardless of
the marks used for \eqref{move}. Move all unaffected top
dots through $g$ by (B). The remaining product belongs
to $V$ by (A) or (C). This proves $gV\subset V$.

For a crossing, move it down past the top dots by (B).
Each correction has an identity or turn in place of the
crossing and therefore lies in $V$ by the preceding paragraph.
The leading term reaches the undotted matching and lies in
$V$ by (A). Bottom dots simply act on the right. Thus $V$
is stable under every arrow, and the last argument of
Theorem~\ref{alg} applies.
\end{proof}

\section{The half-integral exponents and two checks}\label{sec:sign}
\subsection{Two orientations}
Take $\kk=\C$ and all roots in $\tfrac12+\Z$. For a
positive half-integer $i$ the two orientations are
$E_i$ and $F_i$. Under the comparison of Brundan, Wang
and Webster \cite[Theorem 3.12]{BWW} they correspond to
$B_i$ and $B_{-i}$, the weight is negated, and the dot
on the latter has a minus sign. This comparison can be
used on finite symmetric intervals, since every diagram
and every defining relation uses finitely many colors.
There are no additional relations from colors off the
line. Lemma~\ref{finite} confines nonzero words to the line,
and Theorem~\ref{module} needs only signed boundary colors
for the cap columns.
Choose the positive half-integers for the positive signs
on this component in \cite[(3.6)]{BSW}. Then (3.11)--(3.13)
there give the parameters (3.67)--(3.71) of \cite{BWW}
on the half-integral line.

Write $\varepsilon_i=m_i$ and, as in
\cite[(8.2)--(8.4)]{GRS}, put
\[
 \phi_i=m_{-i}+\delta_{i,(-1)^a h}, \qquad
 \kappa_i=\phi_i-\varepsilon_i-\delta_{i,h}
 \quad (i>0).
\]
Then $-\kappa_i=\lambda_i$. The normalized rightmost
bubble specialization at the field point is the augmentation,
which kills all strictly positive degree coefficients.
In oriented notation this gives the monomials of
\cite[(8.7)]{GRS}. Indeed their leading powers are
$\kappa_i+\delta_{i,h}$ and $-\kappa_i$, and the
degree-zero oriented bubble constants are $1$ and
$2^{\delta_{i,h}}$, respectively, by
\cite[Definition 3.1(4)]{GRS}. All coefficients of positive
degree vanish in either notation because the comparison
is graded and identifies the endomorphism rings of the
empty word, generated by the bubble coefficients. The
signed dot relations \eqref{poly} become
\begin{equation}\label{both}
        x^{m_i}=0\text{ on }E_i\vac,\qquad
        x^{m_{-i}}=0\text{ on }F_i\vac \quad (i>0).
\end{equation}
The sign on the downward dot does not affect these powers.

\begin{proposition}\label{ambiguity}
If the two dot relations in \cite[(8.8)]{GRS} are read
with only positive $i$ and exponents $\varepsilon_i,\phi_i$
respectively, then at even level $a$ the resulting data are
identical to those for the polynomial $f(z)(z+h)$ at odd
level $a+1$. That reading cannot recover $W_n(f)$ for
even $a$ and $n\ge1$. Using the signed multiplicities
\eqref{both} recovers the prescribed algebra for every $a$.
\end{proposition}
\begin{proof}
Adjoining the root $-h$ leaves every positive $\varepsilon_i$
unchanged. It adds one to $m_{-h}$ and removes the extra
one in $\phi_h$ because the parity changes. All positive
$\phi_i$ are therefore unchanged. The weight and both bubble
lists agree. At odd level $\phi_i=m_{-i}$ for $i>0$,
so that by \eqref{both} and the comparison in
Section~\ref{sec:inputs} the enlarged list gives dimension
$(a+1)^n(2n-1)!!$. This differs from $D_n$. The final
assertion follows from the same comparison applied to $f$.
\end{proof}

If the upward power relations are already understood as
running over every signed color with $E_{-i}=F_i$, the
extra $\phi_i$ relation is redundant. Proposition~\ref{ambiguity}
specifies precisely which interpretation matters. The proof
of Theorem~\ref{main} uses the independent comparison
\cite[Theorem 10.8]{BSW} throughout. No equality of two
particular transported gradings under the identity map of
the ungraded algebra is needed.

\subsection{One strand}
For a single color $i$ the only endomorphism shape is the
straight line. The boundary variables coincide by
\eqref{move}. The affine corner is $A[x]$ and
\eqref{poly} gives a surjection $A[x]/(f_i(x))$ onto the
corresponding corner of $H_1$. Different colors have no
matching. Summing gives a surjection from a free module
of rank $\sum_i m_i=a$ to a free module of rank $a$, hence
an isomorphism by localization at every maximal ideal.
Thus one obtains $1,x,\ldots,x^{m_i-1}$ for each nonzero
multiplicity, with degrees $0,2,\ldots,2m_i-2$.
This calculation detects the extra exponent already
in the smallest positive rank.

\subsection{A zero loop parameter}
For $f(z)=z+h$ over $\C$ the level is one and
$\omega_0=0$. At rank two the algebra has basis $1,s,e$,
where $s$ is the ordinary crossing and $e$ the ordinary
cup--cap. Here $s^2=1$, $se=es=e$ and $e^2=0$.
The right Brauer dot is $-h$. Relation (2.4) of \cite{BSW}
makes the left dot $-h+s-e$. The orthogonal idempotents
$p_\pm=(1\pm s)/2$ have left generalized eigenvalues $h$
and $-3h$, respectively. They are the word idempotents.
The centered left dot is $-e$ on $p_+$ and zero on $p_-$.
Hence the graded algebra and its Hilbert polynomial are
\[
       \C[t]/(t^2)\ \oplus\ \C,\quad \deg t=2,\qquad 2+q^2 .
\]
In particular, killing every diagram that contains a cup
and a cap when the loop evaluates to zero would lose a
basis element. In Lemma~\ref{isolated} the two new endpoints
must be paired \emph{to each other} for that vanishing argument.

\end{document}